\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Horn rule systems and paired zero tests}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Exponential Size Gaps for Horn Rule Systems and Reconstruction from Paired Zero Tests},
  pdfkeywords={Horn rules, matroid representations, cross-ratios, support distributions, Hellinger distance}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\crat}{\operatorname{cr}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\E}{\mathbb E}
\newcommand{\Zs}{\mathcal Z}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\allowdisplaybreaks[2]
\begin{document}
\title{Exponential Size Gaps for Horn Rule Systems\\[2pt] and Reconstruction from Paired Zero Tests}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Can the zero patterns of linear forms determine the cost of
proving all implications among them? Fix a degree bound $D\ge1$.
We construct two lists of rank $r$ on $2(D+1)r$ labels with
the same implications and the same zero-pattern distribution
over every finite extension of a common finite field. One admits
$O_D(r^2)$ binary Horn rules using $O_D(r\log r)$ auxiliary
linear equations. The other needs exponentially many distinct
premise sets, even at unrestricted width, when each auxiliary
predicate is a system of equations of degree at most $D$ on the
original variables. This construction requires growing fields.
We then test linear combinations of two independent uniform
codewords for zero. Such tests recover every labelled code up
to coordinate scaling exactly when their directions realize
all but at most one possible cross-ratio. Marginals on at most
$r+2$ coordinates suffice, sharply for $q\ge4$ and $r\ge2$.
For fixed $q\ge4$, among inequivalent representations of the
same labelled matroid, the smallest total variation and squared
Hellinger distances have orders $(2/q)^r$ and $(q-1)^{-r}$,
respectively. The worst two-candidate test thus requires
$\Theta_q((q-1)^r)$ records at constant error. We also give
a recovery bound without prior knowledge of the matroid.
\end{abstract}

\noindent\textbf{Keywords.} Horn rules, matroid representations, zero patterns, cross-ratios, Hellinger distance.

\noindent\textbf{2020 Mathematics Subject Classification.} 05B35, 94B05, 68Q17, 62C20.

\section{What a zero pattern leaves out}\label{sec:intro}

On the plane over $\F_7$, take the four labelled forms
\[
                  x,\qquad y,\qquad x+y,\qquad x+a y
                    \qquad (a=2\ \text{or}\ 3).
\]
In either list every two forms are independent. A uniform point
makes all four zero with probability $1/49$, and each specified
singleton is the exact zero set with probability $6/49$. No
other nonempty pattern occurs. Even perfect knowledge of the
pattern probabilities leaves the two lists indistinguishable.

Now draw two independent points and arrange them as the rows of
a matrix. At each label retain the projective direction of the
two evaluations, with a separate symbol when both vanish. This
can be read by testing linear combinations for zero. Consider
the event that the observed directions, in label order, are
\[
                    [1:0],\quad[0:1],\quad[1:1],\quad[1:2].
\]
For $a=2$ its probability is $6/7^4$. The first two directions
force the matrix to be diagonal with nonzero entries, and the
third makes them equal. Each of the six nonzero scalar matrices
then gives the fourth direction. For $a=3$ those same matrices
give $[1:3]$, so the probability is zero.

This example raises two questions. Can information lost in the
first observation matter for proving the visible implications?
How reliably does the second observation restore it? We study
both questions with the labels fixed throughout.

\subsection{Results}

A presentation is one finite set of definite Horn rules that
recovers the visible consequences of \emph{every} input. Each
intermediate name must denote a common zero set of equations on
the original space. We count names and distinct premise sets
separately.

\begin{itemize}
\item \textbf{A cost gap with identical observations.}
Theorem~\ref{thm:gap} gives two lists of rank $r$ and length
$2(D+1)r$ for each fixed degree bound $D$. The first uses
$O_D(r\log r)$ auxiliary labels and $O_D(r^2)$ binary rules.
On the second even a constant success rate on certain bases
requires exponentially many premise sets. The proof bounds
all possible intermediate predicates simultaneously.
\item \textbf{Exact recovery.}
Theorem~\ref{thm:recover} characterizes the permitted directions
by the cross-ratios they realize. Under its criterion, local
supports recover the representation and hence all feasible proof
budgets. For the cost gap itself we arrange a discrepancy on
four designated columns in every bundle
(Proposition~\ref{prop:distinguish}).
\item \textbf{Sampling.}
Theorem~\ref{thm:dist} gives the minimum total variation and
squared Hellinger distances at fixed $q\ge4$ up to constants
depending only on $q$. The two distances decay at different
rates. Section~\ref{sec:sampling} turns the second rate into
testing and reconstruction bounds. We treat separately the cases
where the labelled matroid is supplied and where only records
are available.
\end{itemize}

The field in the first result may grow with the rank. The
statistical minimum in the third result is taken at a fixed
field size over \emph{all} inequivalent pairs with the same
labelled matroid. The two extremal problems have different
examples.

\subsection{Relation to earlier work}

Fischer, Jou and Tsou~\cite{FJT} studied the effect of additional
attributes on the size of dependency systems. Liberatore~\cite{Lib}
studied the size of Horn formulae under forgetting and common
equivalence. Counting distinct bodies is a classical Horn
minimization objective~\cite{BCM}, and matroid Horn functions
encode closure on the ground set~\cite{BBM}.

Li~\cite{Li} studied auxiliary predicates, certificate sizes
and bounded-degree interpretations of prescribed rules. We
use the first-crossing argument of that paper. The additional
step here is to control, on one fixed numerical representation,
the certificates of \emph{all} allowed predicates, including
those chosen after inspecting the representation. This permits
a comparison of the minimum costs of complete systems.

The one-word calculation belongs to the theory of supports
of linear codes and matroids~\cite{Britz}. The two-word alphabet
is the second-order alphabet of Yang~\cite{Yang}. A second-order weight counts occurrences of the symbols.
We retain the symbol at each labelled position. In the language of Kaplan's
exact tuple enumerators~\cite{Kaplan}, our full law identifies
nonzero scalar multiples within each coordinate of a pair.
The character expansion in Section~\ref{sec:distance} is a
special case of the MacWilliams transform for product
partitions~\cite{GL}.

Baker and Lorscheid~\cite{BL,BLF} describe how cross-ratios
classify matroid representations up to rescaling. Our matrix
reconstruction uses the spanning-forest normalization and
induced-cycle arguments of Pendavingh and van Zwam~\cite{PVZ}.
The dependence of a represented tensor product on the
representations of its factors is also known~\cite{Anderson}.
We ask exactly which tests on the second factor identify the
first, how many positions must be observed together and how
small the distances between inequivalent laws can be.

\Needspace{12\baselineskip}
\section{The same implications at different proof costs}\label{sec:cycle}

Let $L=(\ell_e)_{e\in E}$ be a labelled list of linear forms
on $K^r$ spanning its dual. Write $n=|E|$ and
\[
 V_S=\{x:\ell_e(x)=0\text{ for all }e\in S\},\qquad
 \cl_L(S)=\{e:\ell_e\in\spn_K(\ell_i:i\in S)\}.
\]
The latter is precisely the set of visible tests forced by $S$.
Its rank function is $\rk_L(S)=r-\dim V_S$. The closure and the
rank function determine each other. We call these data the
\emph{labelled matroid}. A set of columns is independent if its
rank equals its size. A basis is a maximal independent set, and
a circuit is a minimal dependent set.

\subsection{Rules and observations}

Each label denotes a truth set in $K^r$. A visible label $e$
denotes $\ker\ell_e$. An auxiliary label denotes the common zero
set of finitely many polynomials of total degree at most $D$,
with no bound on their number. No extra variables are introduced.
A rule $P\to z$ is sound if every point satisfying all labels
in its body $P$ satisfies its head $z$. The empty body is allowed.
Its width is $|P|$. A binary rule has width at most two.

Starting with just the visible labels in $S$, add heads whose
bodies are present until no further addition is possible. A
finite system of sound rules is complete if its visible output
is $\cl_L(S)$ for every $S$. Cycles and sharing of conclusions
are allowed. We count the number $A$ of auxiliary labels, the
number $B$ of distinct bodies and the number of individual
rules. A body used for many heads counts only once in $B$.
The costs concern the size of one reusable system, regardless
of how many steps a particular derivation takes.

The restriction on auxiliary meanings is essential. Suppose
instead that arbitrary truth sets are allowed. Fix formal rules
whose forward closure $F(S)$ on labels has the correct visible
part for every input $S$. For any list representing the same
closure, put $Z_x=\{e:\ell_e(x)=0\}$. At $x$ declare exactly
the labels in $F(Z_x)$ true. The visible values are correct
because $Z_x$ is closed. Every rule is sound because $F(Z_x)$
is closed under the rules. Thus without a semantic restriction
all representations admit precisely the same complete formal
systems.

Over $\F_q$ the code $C_L$ consists of the words
$(\ell_e(x))_{e\in E}$. A uniform message gives a uniform word.
Let $Z(X)$ be the set of zero coordinates of a word $X$.
For a uniform word over the extension $\F_{q^d}$,
\begin{equation}\label{eq:ranklaw}
     \Pr\{I\subseteq Z(X)\}=(q^d)^{-\rk_L(I)} .
\end{equation}
Indeed the message lies in a subspace of this codimension.
Inclusion--exclusion gives all exact pattern probabilities.
Thus the labelled one-word law is equivalent to the rank function,
even if all extension degrees are available.

\subsection{A cycle of linear tests}

Take $r\ge3$ vertices in cyclic order. A bundle at position $i$
contains $b$ edges from $i$ to $i+1$, with labels
\begin{equation}\label{eq:cycle}
      e_{i,a}:\ x_i-g_{i,a}x_{i+1}=0,\qquad
      1\le i\le r,\quad 1\le a\le b,\qquad x_{r+1}=x_1.
\end{equation}
The gains are nonzero, distinct within each bundle, and satisfy
\begin{equation}\label{eq:unbalanced}
         \prod_{i=1}^r g_{i,a_i}\ne1
                     \qquad ((a_1,\ldots,a_r)\in[b]^r).
\end{equation}
A transversal chooses one edge from each bundle. A partial
transversal chooses at most one from each. Here $[b]=\{1,\ldots,b\}$. With these gain conditions a
component with a cycle has no free parameter. This is the
gain-graph representation of a bicircular matroid~\cite{ZasIV,ZasVII}.

\Needspace{22\baselineskip}
\begin{theorem}[Exponential cost gap]\label{thm:gap}
Fix an integer $D\ge1$ and set $b=2(D+1)$. For every $r\ge3$ there are
two lists $L^+,L^-$ of the form~\eqref{eq:cycle}, of rank $r$
and length $n=br$, with the following properties.
\begin{enumerate}
\item They have identical labelled closure and exactly the same
realizable visible zero patterns.
\item On $L^+$ a complete binary system uses $O(br\log r)$
auxiliary single linear equations and $O(b^2r^2)$ rules.
\item On $L^-$ let any sound system of degree at most $D$
derive at least one new visible label on a fraction $\eta$ of
the $b^r$ transversals. Then
\begin{align}
 A&\ \ge\ \eta\,\frac{D+1}{D}\,
                2^{\floor{(r-1)/k}+1}
      &&\text{at width }2\le k\le r-1,\label{eq:A}\\
 B&\ \ge\ \eta\,\left(\frac{D+1}{D}\right)^2\,
                2^{\floor{(r-1)/2}+1}
      &&\text{at arbitrary width}.\label{eq:B}
\end{align}
In particular one can take $\eta=1$ for complete systems.
\end{enumerate}
The lists can have integer entries of polynomial bit length for
fixed $D$. Over $\QQ$ and, outside finitely many primes for each
length, over every finite extension of the reduced prime field, the
same conclusions hold. Over each such finite field the one-word
laws agree. Pairs also exist over all sufficiently large finite
fields in each fixed characteristic.
\end{theorem}

The finite exclusions can depend on $r$ and $D$. Rules and
auxiliary equations may be chosen afresh over each field.
The exponential comparison is in the number of visible labels
at fixed $D$. Section~\ref{sec:field} explains why the field
size matters for this construction.

\begin{lemma}\label{lem:closure}
In the spanning graph of an input call a component cyclic if
it contains a cycle, including a pair of parallel edges.
The closure consists of the given edges and every edge joining
vertices in cyclic components, possibly different ones.
Each transversal is a basis and each proper subset of it is closed.
\end{lemma}
\begin{proof}
Two supplied edges with the same endpoints force both endpoint
coordinates to zero. A transversal does the same at all vertices
by~\eqref{eq:unbalanced}. A zero propagates in either
direction along any supplied edge. All remaining components are
paths, including isolated vertices. Each has a free parameter
and every vertex on it is a nonzero multiple of that parameter.
An absent edge across components with at least one free parameter
can thus fail. Within one path, an extra edge would either impose
a conflicting parallel ratio or complete the entire cycle. Both
fail on a nonzero path assignment. This proves the formula.
\end{proof}

Every exact zero pattern is closed. Conversely, for a closed
$S$, each label outside $S$ cuts a proper subspace out of $V_S$.
Their union cannot cover $V_S$ over an infinite field, or over
a finite field of size greater than $n$ by counting. Thus every
closed set is realized over the fields we will use.

\subsection{A small system from a balanced tree}\label{sec:easy}

Take $g_{i,a}=c^a$ at every position, where $c=2$ over $\QQ$
or $c$ has multiplicative order greater than $rb$. Every full
product is $c^m$ with $r\le m\le rb$. An interval of length $j$
has only $(b-1)j+1$ possible exponents, although there are $b^j$
edge choices.

Split the ordered interval $[1,r]$ recursively into halves of
nearly equal length. A nonroot interval starting at $i$, of
length $j$, has states
\[
                 x_i=c^m x_{i+j},\qquad j\le m\le bj .
\]
Leaves are visible. Each pair of child states implies the parent
state with the sum of their exponents. At the root the pair
implies $x_1=0$ directly. Add the $r$ coordinate zero tests.
Two distinct edges in a bundle imply both endpoint zeros. An edge
and one endpoint zero imply the other zero, and two endpoint zeros
imply every edge between them. These rules are sound. A cyclic
component contains a double edge or a transversal, so the rules
are complete by Lemma~\ref{lem:closure}.

At each tree depth the sum of interval lengths is at most $r$.
For a node with child lengths $j_1,j_2$, there are at most
$b^2j_1j_2$ combinations. The sum of $j_1j_2$ over internal
nodes is $\binom r2$, since each pair of leaves is first joined
at just one node. Including the local rules proves the claimed
upper bounds.

For a concrete comparison let $D=1$ and $r=40$, giving $160$
visible labels. A node of length $j$ has $s_j=3j+1$ possible
exponents. Nonroot internal lengths $2,3,5,10,20$ occur with
multiplicities $16,8,8,4,2$, respectively. This gives $566$
interval labels and $40$ vertex tests. Summing $s_{j_1}s_{j_2}$
over the internal nodes, including the root, gives $7\,707$
tree rules with distinct bodies. The local rules in each bundle
add $2\binom42+12=24$ rules and $\binom42+8+1=15$ bodies.
The following counts concern complete systems.
\[
\begin{array}{lrr}
\toprule
\text{Resource}&\text{Construction on }L^+&\text{Lower bound on }L^-\\
\midrule
\text{Auxiliary labels at width two}&606&2^{21}\\
\text{Distinct bodies, any width}&8\,307&2^{22}\\
\text{Individual rules, any width}&8\,667&2^{22}\\
\bottomrule
\end{array}
\]
The last lower bound follows because every body must occur
in at least one rule.

\section{How many inputs can one predicate certify?}\label{sec:geometry}

Distinct path products would obstruct the preceding construction
but would say little about proofs using other predicates. We
need a bound that applies to every possible choice of auxiliary
equations. We first prove it over a field of rational functions.
An argument with ranks of finite matrices will transfer it to numerical lists.

\subsection{Minimal certificates after some edges are fixed}

Let $R$ be a partial transversal. For a label $z$, a residual
certificate is a set $T$ disjoint from $R$ such that $V_{R\cup T}$
is contained in the truth set of $z$. Minimality refers to inclusion
of $T$ with $R$ fixed. We count only nonempty minimal certificates
for which $R\cup T$ is a partial transversal of size less than $r$.
Write $\mathcal T_R(z)$ for this family.

\begin{theorem}[Weighted certificate bound]\label{thm:weight}
Over any ground field take the $rb$ gains algebraically independent
and work over their rational function field or any extension of it.
For every predicate $z$ defined by simultaneous equations of
degree at most $D$, even with coefficients depending on all
the gains, we have
\begin{equation}\label{eq:weight}
        \sum_{T\in\mathcal T_R(z)}(D+1)^{-|T|}
                   \ \le\ \frac{D}{D+1}.
\end{equation}
\end{theorem}

\begin{proof}
Work inside $V_R$. Suppose $\mathcal T=\mathcal T_R(z)$ is
nonempty. For $T\in\mathcal T$ write $W_T=V_{R\cup T}$.
All relevant edge sets are forests, so $W_T$ has codimension
$|T|$ in $V_R$. The following separation step is the main point.

\smallskip
\noindent\emph{Separating a certificate at one of its edges.}
For $e\in T$ we claim there is a polynomial $Q_{T,e}$ of degree
at most $D$ which vanishes identically on every $W_S$ with
$S\in\mathcal T$ and $e\notin S$, but does not vanish identically
on $W_T$.

Let $K'$ be the field generated over the ground field by all
gains except $g_e$. The spaces in the vanishing conditions and
$W=V_{R\cup(T\setminus\{e\})}$ are defined over $K'$. By
minimality one of the defining equations for $z$ vanishes on all
the indicated spaces but has nonzero restriction to $W$.
We can choose a polynomial $Q$ with these properties over $K'$
itself. Indeed restriction is linear in the coefficients of
bounded-degree polynomials. The assertion that the common
kernel of some restriction maps is not contained in another
kernel amounts to a strict rank increase on stacking the last map
under the preceding ones. This rank test is unchanged by
extension of scalars. The fields in which the original predicate is evaluated
are infinite, so vanishing on each linear space is a polynomial
identity.

On $W$ the two endpoint coordinates $u,v$ of $e$ are independent.
Otherwise its endpoints would already be connected in the forest.
Use them as the first two coordinates on $W$, with remaining
coordinates $y$. Passing from $W$ to $W_T$ substitutes $u=g_ev$.
The map
\[
         K'[u,v,y]\longrightarrow K'(g_e)[v,y],
               \qquad u\longmapsto g_ev
\]
fixing $v,y$ is injective. In fact the monomials $u^i v^j$ map to
$g_e^i v^{i+j}$, with distinct exponent pairs, and $g_e$ is
transcendental over $K'$. Thus $Q|_{W_T}$ is nonzero. This gives
$Q_{T,e}$ as claimed. The step removes $g_e$ from the coefficients
of a witness, even if the original equations involved that gain.

\smallskip
\noindent\emph{Counting components.}
Some defining polynomial $f_0$ vanishes on every $W_T$ but is
nonzero on $V_R$, again by minimality. Extend scalars to an
algebraic closure and in $V_R$ cut out the common zero set of
\[
        f_0,\qquad
        \ell_e Q_{T,e}\quad(T\in\mathcal T,\ e\in T).
\]
Each $W_S$ lies in this set. An irreducible component containing
$W_T$ cannot lie in the zero set of $Q_{T,e}$ for $e\in T$.
It must therefore lie in every $\ker\ell_e$ for $e\in T$,
so it equals $W_T$. Distinct certificates give distinct
components, since they are incomparable and the separating
polynomials distinguish them.

Give a component $Y$ weight $\deg Y/(D+1)^{\operatorname{codim}Y}$,
with codimension in $V_R$. The first cut has total weight at
most $D/(D+1)$. Each subsequent cut has degree at most $D+1$.
A component contained in the cutting hypersurface is retained.
For any other component the nonempty pieces have codimension
one more, and their degrees sum to at most $(D+1)\deg Y$ by
the affine B\'ezout inequality~\cite{Heintz}. Removing duplicates
or nonmaximal pieces only decreases the total weight. Each
$W_T$ has degree one, proving~\eqref{eq:weight}.
\end{proof}

The constant is sharp for $b\ge D$. With $R=\varnothing$ take
$z$ to be the equation $\prod_{a=1}^D\ell_{1,a}=0$.
The polynomial is nonzero, and each of the $D$ singleton edges
is a minimal certificate. Their weights already sum to $D/(D+1)$.

\subsection{Choosing the gains before the proof system}\label{sec:special}

\begin{proposition}\label{prop:special}
Fix $r,b,D$ and a characteristic (possibly zero). There are
finitely many polynomial nonvanishing conditions on the gains,
satisfied at the generic point in that characteristic, that guarantee
\eqref{eq:weight} for all $R$ and all predicates simultaneously.
This holds over any extension of a field satisfying the conditions
and having more than $D$ elements.
\end{proposition}
\begin{proof}
Let $H=\binom{r+D}D$. For every proper partial transversal $J$,
write $M_J$ for the matrix restricting polynomials of degree
at most $D$ in the original $r$ coordinates to $V_J$. On each
oriented path take the terminal vertex as a free variable.
Every other coordinate is that variable times a product of
gains. Thus $M_J$ has $H$ columns, at most $H$ rows and entries
that are integer polynomials of degree at most $D(r-1)$ in the
gains. No division is needed. This includes $J=\varnothing$.

Stack these matrices for all such $J$. Require every generically
nonzero minor of this stack to remain nonzero. Every
identically zero minor stays zero upon evaluation, so every
substack retains its rank. Over a field larger than $D$ the
formal restrictions detect vanishing on points by interpolation.

For a predicate on the numerical list, fix $R$ and its family
$\mathcal T$ of counted certificates. Stack $M_{R\cup S}$ for
$S\in\mathcal T$. For each $T\in\mathcal T$ and $e\in T$,
appending $M_{R\cup(T\setminus\{e\})}$ strictly increases rank.
Indeed one defining polynomial witnesses this by minimality.
The same strict inequalities hold at the generic point.
Take one witnessing polynomial per deletion there and impose
all of them simultaneously. Every equation vanishes on all the prescribed spaces. For
each one-edge deletion at least one equation fails, so no proper
subset of that certificate suffices. Each $T\in\mathcal T$ is
therefore minimal for this single predicate. Theorem~\ref{thm:weight} bounds its
certificate family and hence the desired subfamily. This
argument also covers coefficients chosen over an extension.
\end{proof}

The stack has at most $(b+1)^rH$ rows. Its minors have order at
most $H$ and degree at most $HD(r-1)$. For fixed $D$, the number
of minors is at most $(1+(b+1)^r H^2)^{O(H)}$. Multiplying the
nonzero ones, together with the gain conditions in
Section~\ref{sec:cycle}, gives a nonzero polynomial of degree
at most $2^{n^{O_D(1)}}$. The estimate also permits polynomially
many extra nonvanishing conditions of bounded degree. A grid
with more entries per coordinate than the total degree contains
a point of nonvanishing, by repeated univariate interpolation.
Over $\QQ$ a positive integer grid therefore gives entries of
polynomial bit length. In each fixed characteristic the same
argument works over every sufficiently large finite field.

\section{Lower bounds for labels and premise sets}\label{sec:cost}

Fix gains satisfying Proposition~\ref{prop:special}. Sample a
uniform transversal $S$, independently choosing an edge in each
bundle. Put
\[
       \alpha=\frac{D}{D+1},\qquad \rho=\frac{b}{D+1}.
\]
Fix a partial transversal $R$ before sampling. Conditional on
$R\subseteq S$, a compatible residual certificate $T$ is present
with probability
$b^{-|T|}$. Thus for every label $z$,
\begin{equation}\label{eq:moment}
 \E\left[\sum_{\substack{T\in\mathcal T_R(z)\\T\subseteq S\setminus R}}
     \rho^{|T|}\ \middle|\ R\subseteq S\right]\le\alpha .
\end{equation}
The bound includes visible labels, whose equations have degree one.

\subsection{The first large certificate}

Let $\lambda_z(S)$ be the minimum size of a subset of $S$ forcing
$z$, with value infinity if none exists. This quantity is semantic.
A subset may force $z$ without deriving it by the given rules.
Input labels have $\lambda\le1$. By Lemma~\ref{lem:closure} a
missing visible label has $\lambda=r$.

Assume $\rho>1$ and width at most $k$, $2\le k\le r-1$. Put
$t=\floor{(r-1)/k}$. On a successful input stop at the first
derived label with $\lambda>t$, as in the certificate
argument of~\cite[Theorem~5.1]{Li}. The union of certificates for
its premises shows that $\lambda\le kt<r$. This label must
be auxiliary. A smallest certificate contributes at least
$\rho^{t+1}$ in~\eqref{eq:moment} with $R=\varnothing$.
The probability for each fixed label is at most
$\alpha\rho^{-(t+1)}$. Summing over the $A$ labels gives
\begin{equation}\label{eq:generalA}
          A\ge \eta\,\alpha^{-1}\rho^{\floor{(r-1)/k}+1}.
\end{equation}

\subsection{Counting distinct bodies without a width bound}

Keep $\rho>1$ and take $t=\floor{(r-1)/2}$, with no width bound. At the first
crossing of $t$, the body $P$ of the rule has two properties.
Each of its premises has a certificate of size at most $t$ inside
$S$, but no subset of $S$ of size at most $t$ forces all of $P$.
Otherwise soundness would give a small certificate for the head.
These properties depend only on the body, even if it is used
for many heads.

Fix $P$ and build a tree before drawing $S$. A node is a partial
transversal $R$, starting with the empty set. Mark a node and
stop if $|R|>t$. Otherwise stop without marking if $R$ forces
all of $P$. At any remaining node take the first premise $z$
in a fixed ordering of $P$ that is not forced by $R$. Form a
child $R\cup T$ for every $T\in\mathcal T_R(z)$ of size at most
$t$. If there are none the branch ends unmarked. All steps
increase size and stay within $2t<r$.

If the two properties above hold, we can follow children inside
$S$ until a mark is reached. At size at most $t$, the second
property prevents stopping with all of $P$ forced. A small
certificate for the selected premise, after deleting elements
already in $R$ and minimizing, supplies a child by the first
property.

Assign a node weight $\Pr(R\subseteq S)\rho^{|R|}$, counting
repetitions separately. By~\eqref{eq:moment} its children have
total weight at most $\alpha$ times its own. The root has weight
one. Neither the root nor any child of the root can be marked,
since the first increment is at most $t$. Thus the total weight
at level two is at most $\alpha^2$, and the sum at all marked
leaves is at most $\alpha^2$ as well. Each mark has size at
least $t+1$. For a given body the probability of a crossing is
therefore bounded by
\[
  \sum_{R\text{ marked}}\Pr(R\subseteq S)
      \le \rho^{-(t+1)}
            \sum_{R\text{ marked}}\Pr(R\subseteq S)\rho^{|R|}
      \le \alpha^2\rho^{-(t+1)} .
\]
Summing over distinct bodies gives
\begin{equation}\label{eq:generalB}
        B\ge \eta\,\alpha^{-2}\rho^{\floor{(r-1)/2}+1}.
\end{equation}
The tree was chosen independently of the random input. No
conditioning on a derivation selected after seeing $S$ is used.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:gap}]
Set $b=2(D+1)$, so $\rho=2$. Take the small presentation from
Section~\ref{sec:easy} and the other gains from
Proposition~\ref{prop:special}. Equations~\eqref{eq:generalA}
and~\eqref{eq:generalB} give the two lower bounds. Each
transversal spans the list and omits visible labels, so complete
recovery gives $\eta=1$.

For the integer lists, exclude primes dividing any retained
nonzero value in the specialization, primes at most $n$, and
those for which $2$ is zero or has order at most $rb$. All
excluded sets are finite for fixed $r,b,D$. A minor identically
zero over the rational function field has zero integer
coefficients and stays zero upon reduction. The retained ranks
therefore hold over every extension of each remaining prime
field. For a separately prescribed characteristic use the grid
argument there and choose $c$ of order greater than $rb$ in
the common sufficiently large field. Lemma~\ref{lem:closure}
and~\eqref{eq:ranklaw} finish the comparison.
\end{proof}

\subsection{How large must the field be?}\label{sec:field}

On any list of the form~\eqref{eq:cycle} over $\F_q$ satisfying
the gain conditions, the tree in Section~\ref{sec:easy} can
store the actual products instead of exponents. There are at
most $q-1$ products per interval, so $O(rq)$ labels and
$O(rq^2)$ rules always suffice. In particular, this family
cannot give the asserted gap at fixed $q$.

For the specialization used here we can be more precise.
Consider paths choosing one edge in each of the first $r-1$
bundles. For each product $u$, every path with this product
is a minimal certificate for $x_1=u x_r$. Indeed deleting
an edge separates the endpoints, leaving them independent.
By~\eqref{eq:weight} there are at most $D(D+1)^{r-2}$ such
paths per product. The $b$ inverses of the last gains cannot
occur by~\eqref{eq:unbalanced}. Thus the weighted bound forces
\begin{equation}\label{eq:qminimum}
 q-1-b\ \ge\ \frac{b^{r-1}}{D(D+1)^{r-2}}
      =\frac{D+1}{D}\,2^{r-1}
        \qquad\bigl(b=2(D+1)\bigr).
\end{equation}
This is a necessary condition for the uniform certificate
estimate on this list. It is not asserted for arbitrary
representations with high proof costs. We make no claim of an
exponential lower bound in the bit length of an encoded matrix.

\begin{example}[A finite check]\label{ex:small}
Over $\F_{1000003}$ take three bundles of size four. Use gains
$(2,4,8,16)$ in each bundle of the first list and the rows of
\[
                  \begin{pmatrix}
                  2&3&5&7\\11&13&17&19\\23&29&31&37
                  \end{pmatrix}
\]
in the second. Both lists satisfy~\eqref{eq:unbalanced}.
The numbers of subsets of ranks $0,1,2,3$ are $1,12,81,4002$.
The first list uses ten auxiliary labels in the balanced
construction, seven interval states and three zero tests.
The resulting system has $116$ rules with $89$ distinct bodies.

The $48$ two-edge partial transversals in each list give $48$
projective points in the message plane. Joining each pair of
points, removing the visible lines and counting distinct lines
by their occupancy gives
\[
\begin{array}{lrrr}
\toprule
 &\text{two points}&\text{three points}&\text{four points}\\
\midrule
\text{Powers of two}&756&6&3\\
\text{Prime gains}&792&0&0\\
\bottomrule
\end{array}
\]
A nonvisible line meeting four points gives four minimal pairs
for a single linear predicate. Their combined weight at $D=1$ is $4/2^2=1$, exceeding
the bound $1/2$ in~\eqref{eq:weight}. Thus the first list
cannot satisfy the simultaneous certificate estimate. The
second list admits no such line. The asymptotic proof uses the simultaneous specialization,
independently of these counts.
\end{example}

\Needspace{10\baselineskip}
\section{Which paired zero tests recover a representation?}\label{sec:recover}

A linear code $C\subseteq\F_q^n$ of dimension $r$ is the row
space of a full-row-rank generator matrix with columns $v_i$.
Its labelled matroid is the rank function of these columns.
Puncturing the code to a set of coordinates means projecting
onto those coordinates. Two codes are \emph{diagonally equivalent} if
one is obtained from the other by multiplying the coordinates
by nonzero scalars. For generators this allows an invertible
change of row basis as well. We allow neither a coordinate
permutation nor a field automorphism.

Draw $X,Y$ independently and uniformly from $C$. For a nonempty
set $T\subseteq\PP^1(\F_q)$ record the array
\begin{equation}\label{eq:tests}
       \big(\mathbf 1\{aX_i+bY_i=0\}\big)_{i,\,[a:b]\in T}.
\end{equation}
Write $P_T(C)$ for its law. All coordinates and directions use
the \emph{same} pair of words. A marginal on a set of labels
keeps every tested direction there. Its support is the set of
bit arrays with positive probability. A nonzero pair at a coordinate can
give at most one hit, at the direction whose linear combination
vanishes. For the full set of directions the record at $i$ is
equivalently the symbol
\[
 Z_i=\begin{cases}
 0 &(X_i,Y_i)=(0,0),\\
 [X_i:Y_i]&\text{otherwise},
 \end{cases}
 \qquad Z_i\in\Zs=\{0\}\sqcup\PP^1(\F_q).
\]
Write $P_C$ for this full law. A hit at $[a:b]$ on a nonzero
pair means $Z_i=[-b:a]$. The map between these two projective
lines is a projectivity.

There is a useful matroid interpretation. A pair of messages
is one vector of dimension $2r$. The tested forms have columns
\[
             \begin{pmatrix}a v_i\\ b v_i\end{pmatrix},
                     \quad i\in E,\quad [a:b]\in T .
\]
This is a represented tensor product~\cite[Section~2]{Anderson}.
By~\eqref{eq:ranklaw}, its labelled ranks determine $P_T(C)$.
Conversely, its closure can be read from the support by looking
for violations of implications. This works even if the tested
columns do not span the entire message dual. The question is
when this larger matroid determines the original representation.

For distinct projective points let $\crat(a,b,c,d)$ be the
image of $d$ under the unique projectivity carrying $a,b,c$ to
$\infty,0,1$, in that order. Let $\mathcal R(T)$ consist of the
cross-ratios of all ordered quadruples of distinct points of $T$,
and put $\mathcal Q_q=\F_q\setminus\{0,1\}$.

\begin{theorem}[Direction criterion and locality]\label{thm:recover}
For nonempty $T$ the following are equivalent.
\begin{enumerate}
\item For any two codes of the same length, equality of $P_T$
is equivalent to diagonal equivalence.
\item This holds for dimension two and length four with every
pair of columns independent.
\item $|\mathcal Q_q\setminus\mathcal R(T)|\le1$.
\end{enumerate}
Under these conditions the supports of marginals on at most
$r+2$ coordinates suffice for recovery at rank $r$. For $q\ge4$
and $r\ge2$, even the probabilities of all full-direction
marginals on at most $r+1$ coordinates need not suffice.
\end{theorem}

\subsection{Four points and one missing value}

Every diagonal scaling preserves the observations. For each fixed direction
the tested combination is a uniform codeword, of which only
the zero pattern is observed. From the support one can decide
whether zeros on $J$ imply a zero at $i$, by checking for a
counterexample on $J\cup\{i\}$. Greedily building bases, one
only needs $|J|\le r$, and the resulting ranks determine the
labelled matroid.

In dimension two a pair of messages acts on the columns by a
uniform $2\times2$ matrix. The zero matrix gives a fixed record.
Conditional on rank one, the kernel and image are independent
uniform lines, since each pair of lines occurs $q-1$ times.
Thus the law on nonzero columns in this case depends only on
the labelled classes of proportional columns. Conditional on
rank two, the action is uniform on $\PGL_2(q)$ of order
\[
                         g=q(q^2-1).
\]
A projectivity is uniquely determined by the images of three
distinct points and can send them to any three distinct points.
Thus probabilities of prescribed hits at up to three distinct
column directions are universal. For four distinct column
directions and four distinct prescribed hits the conditional
probability is $1/g$ if the two ordered cross-ratios agree and
zero otherwise. Repeated targets on distinct column directions are
impossible at rank two.

If two different cross-ratios are missing from $\mathcal R(T)$,
the corresponding quadruples with first three points
$\infty,0,1$ are inequivalent. In the invertible case all joint
hit probabilities agree by the preceding calculation. They
determine the entire array law by inclusion--exclusion, even
when some directions go unobserved. The other two ranks agree
as well. This proves that (2) implies (3).

Conversely, when $|T|\ge4$, the event of exactly one hit at
each of four coordinates, in four distinct prescribed directions,
requires an invertible matrix. Hence its presence in the support
detects the specified cross-ratio. If every such query fails,
condition (3) leaves at most one possible value. When $|T|<4$
and (3) holds, $q\le3$. Then the matroid alone decides every
possible four-point comparison, with no four distinct directions
at all for $q=2$.

For instance, over $\F_5$ the three possible values $2,3,4$
are obtained by reordering any one quadruple. Indeed the
transformations $\lambda\mapsto1/\lambda$ and
$\lambda\mapsto1-\lambda$, induced by swaps, act transitively
on these values. Over $\F_7$ there are two orbits,
$\{2,4,6\}$ and $\{3,5\}$. These swaps generate the possible
changes of value, since the adjacent swaps of the four positions
act by inversion, subtraction from one, and inversion, respectively.
Thus four tested directions suffice over $\F_5$ but never over
$\F_7$.

The allowance of one missing value is genuine. A unique missing
$\lambda$ would have to satisfy $\lambda=1/\lambda=1-\lambda$,
which forces characteristic three and $\lambda=-1$.
In $\F_9=\F_3(\iota)$ with $\iota^2=-1$, take
$T=\{\infty,0,1,\iota\}$. Reordering gives the six values
$\pm\iota,1\pm\iota,-1\pm\iota$, leaving just $-1$.
This set therefore identifies all representations.

\subsection{Reading the remaining entries of a generator}

We adapt the forest normalization and induced-cycle argument
of~\cite[Lemmas~2.17 and~2.19, Corollary~2.20]{PVZ}, keeping
track of the columns needed for each observation. Fix a basis
and write the generator in the corresponding order
as $[I_r\mid A]$. The bipartite graph with one vertex per basis
row and one per nonbasis column, and edges at the nonzero
entries of $A$, is known from the ranks of single exchanges.
It includes isolated vertices. Multiplying rows and columns
by nonzero scalars, with compensating scalings on the basis,
sets all entries on a chosen spanning forest to one. This can
be done successively away from a root of each tree. The
remaining freedom on each component leaves every entry unchanged.

Process the other edges in increasing order of the distance of
their endpoints in the forest. For the current edge restrict
to vertices of its forest path. Within this set take a shortest
alternate path between its endpoints, avoiding the edge. The
resulting cycle has no chord, since a chord would shorten the
alternate path. Every other edge on it has smaller forest
distance, so its entry is already known.

Number the rows of this cycle $1,\ldots,s$ in cyclic order,
and its columns $j_1,\ldots,j_s$, with $j_i$ incident to $i$
and $i+1$ cyclically. Arrange that the unknown is at $(1,j_s)$.
To contract independent columns we pass to the quotient by
their span. Contract the basis columns off the cycle and then
$j_2,\ldots,j_{s-1}$. This contracts $r-2$ independent columns.
Indeed after the first contractions the intermediate columns
give a path of relations among $e_2,\ldots,e_s$ with both
coefficients on every link nonzero. The quotient has basis
$\bar e_1,\bar e_2$ and $\bar e_s=\gamma\bar e_2$ for a known
$\gamma\ne0$. For $s=2$ take $\gamma=1$. The other two images are
\[
    \bar v_{j_1}=a\bar e_1+b\bar e_2,\qquad
    \bar v_{j_s}=x\bar e_1+c\gamma\bar e_2 ,
\]
where only $x$ is unknown and all displayed coefficients are
nonzero. In the coordinate $[u:v]\mapsto u/v$ their slope
ratio is $xb/(c\gamma a)$. This equals one in the parallel
case, detectable from ranks. Otherwise it is the ordered
cross-ratio of $\bar e_1,\bar e_2,\bar v_{j_1},\bar v_{j_s}$.
In either case we recover $x$.

For $|T|\ge2$ a pair is zero exactly when it hits every tested
direction. Conditioning on zero pairs on the contracted columns
gives two independent uniform functionals on the quotient.
The conditioning event has positive probability, so the
four-point query requires only support on $(r-2)+4$ coordinates.
For $|T|=1$ under (3) the rank information already suffices,
as above. Ranks zero and one have no cycles to process.
This proves (3) implies (1), and (1) implies (2) directly.
If the graph has $e$ edges and $c_0$ components, the number of
edges to process is
\begin{equation}\label{eq:m}
                            m=e-n+c_0 .
\end{equation}
The forest and shortest paths can be fixed using the graph
alone, with ties broken by labels. In particular, choosing the
$m$ sets of $r+2$ positions does not require knowing the
unknown entries, or even the whole matroid.

\subsection{Why one fewer coordinate can fail}

Write $C^\perp$ for the orthogonal complement of $C$ under
the usual dot product. Take $h=r+2\ge4$. Choose two dimension-two codes of length $h$
on four distinct directions, with the same nonempty labelled
classes but different ordered cross-ratios. These exist for
$q\ge4$. Take their orthogonal complements as the two codes of
interest. They have equal ranks on all subsets by the dual
rank formula
\begin{equation}\label{eq:dualrank}
   \rk_{C^\perp}(J)=|J|-\dim C+\rk_C(E\setminus J),
\end{equation}
which follows by counting relations supported in $J$.
They are inequivalent because duality inverts diagonal scalings.
Deleting any coordinate in a primal code corresponds on its
dual to setting that coordinate to zero and deleting it.
This leaves a one-dimensional dual code whose support is the
complement of the deleted label's direction class. Such a code
is determined up to scaling by its support. Thus every proper
puncturing gives equivalent codes. A uniform word projects to a
uniform word, proving the sharpness assertion of
Theorem~\ref{thm:recover}.

\begin{corollary}\label{cor:budgets}
Under the direction criterion the exact marginal supports above
determine all feasible combinations of degree, width, numbers of
labels, bodies and rules, even for a prescribed rule system
whose auxiliary interpretations are to be chosen. This holds
also after extension of the ground field.
\end{corollary}
\begin{proof}
Coordinate scalings do not change visible kernels. Pullback by
an invertible linear change of message variables preserves degree,
all truth-set inclusions and the formal forward derivations.
Use the inverse map for the converse. The same maps work after
scalar extension. This identifies the feasible costs without
claiming an efficient algorithm for optimizing them.
\end{proof}

\subsection{Testing the two cost-separated lists}

\begin{proposition}\label{prop:distinguish}
Under equal prior probabilities, no number of independent
one-word zero patterns distinguishes the lists of
Theorem~\ref{thm:gap} with success probability above $1/2$,
even with adaptive choice of the retained fields. The lists
can be chosen so that, over
the indicated finite fields, their full paired laws have total
variation at least
\[
          1-(1-\theta_q)^{\floor{r/2}},\qquad
              \theta_q=(1-q^{-1})(1-q^{-2}).
\]
One record then suffices for a test with each error at most
$(1-\theta_q)^{\floor{r/2}}/2$.
\end{proposition}
\begin{proof}
For one-word tests the conditional law of the next observation
given the past and the field chosen is common to the two
candidates by~\eqref{eq:ranklaw}. Induction gives identical
transcript laws. This experiment allows fresh uniform words
only, with no choice of their values.

In every bundle require different ordered cross-ratios of
the first four column directions in the two lists. Fix the
first list. For the second, each extra requirement after
clearing denominators is a bounded-degree nonvanishing
condition, since the fourth direction varies freely with its
gain once three distinct directions are fixed. These conditions
are allowed in Section~\ref{sec:special}. For integer lists
also exclude the primes dividing the additional nonzero values.

On four such columns the two-message matrix on their endpoints
is uniform. It has rank two with probability $\theta_q$.
In this case four distinct nonzero projective symbols identify
the candidate by their cross-ratio. The other ranks give identical
laws for the two lists and never give that event. Hence the
four-coordinate total variation is exactly $\theta_q$.
Choose $\floor{r/2}$ bundles with disjoint endpoints.
Their observations are independent under either candidate.
Use the first informative bundle and toss a fair coin if none
is informative. The event of seeing the first candidate's cross-ratio on at
least one selected bundle has probability
$1-(1-\theta_q)^{\floor{r/2}}$ under that candidate and zero
under the other. This proves the total variation bound.
\end{proof}

\section{The closest inequivalent paired laws}\label{sec:distance}

The preceding test succeeds because a local event is relatively
frequent. To study the opposite extreme, fix $q\ge4$. For two
discrete laws use the conventions
\[
  \TV(P,Q)=\tfrac12\sum_z|P(z)-Q(z)|,\qquad
  H^2(P,Q)=\sum_z(\sqrt{P(z)}-\sqrt{Q(z)})^2 .
\]
At rank $r\ge2$ minimize these quantities for $P_C,P_{C'}$ over
diagonally inequivalent codes with the same labelled matroid,
allowing any common length. Write $d_{\rm TV}(q,r)$ and
$d_{H^2}(q,r)$ for the respective minima. These exist. Zero
columns give fixed symbols and proportional columns give repeated
symbols. Removing them preserves both distances and the
equivalence question, leaving at most $(q^r-1)/(q-1)$ positions.
The sharpness example in Section~\ref{sec:recover} makes the
family nonempty.

\begin{theorem}[Sharp orders of separation]\label{thm:dist}
With constants depending only on $q$,
\begin{equation}\label{eq:orders}
 d_{\rm TV}(q,r)\asymp_q(2/q)^r,\qquad
 d_{H^2}(q,r)\asymp_q(q-1)^{-r}.
\end{equation}
One family of pairs attains both upper bounds up to constants.
\end{theorem}

\subsection{Reducing the lower bounds to dual dimension two}

Choose a smallest set of coordinates on which the punctured
codes are inequivalent. Write $h$ for its size and $s$ for its
rank. Applied to this restriction, Theorem~\ref{thm:recover}
implies $h\le s+2$. If $h-s\le1$, the dual is zero or generated
by one word with support determined by~\eqref{eq:dualrank},
so equivalence follows. Hence
\[
                         h=s+2\le r+2 .
\]
Each dual generator has no zero column. Such a column would
make the primal coordinate free, contradicting minimality.
The duals have the same labelled classes of proportional columns
by~\eqref{eq:dualrank} and at least four distinct directions,
since three or fewer always match under a projectivity. Among
four representatives there is a cross-ratio discrepancy.
Match any three distinct directions and take a fourth on which
the match fails.

Both distances can only decrease on taking a marginal, by
the triangle inequality for total variation and Cauchy--Schwarz
for the affinity $\sum_z\sqrt{P(z)Q(z)}=1-H^2(P,Q)/2$.
It suffices to bound the distances for this restricted pair.
In the calculations below $C,C'$ refer to length-$h$ codes
with the dual properties just listed. Minimality itself will
no longer be required.

\subsection{An expansion indexed by projective symbols}

Use as reference $R$ the product law of $h$ independent symbols
from uniform pairs of field elements. Its one-coordinate law is
\[
        R_1(0)=q^{-2},\qquad R_1(a)=(q-1)q^{-2}
                                      \quad(a\in\PP^1(\F_q)).
\]
Put $f_0=1$, and for a projective point $a$ let
\[
 f_a(z)=\begin{cases}
 1 & z=0\ \text{or}\ z=a,\\
 -1/(q-1)&\text{otherwise}.
 \end{cases}
 \qquad F_w(z)=\prod_{i=1}^h f_{w_i}(z_i).
\]
Here $f_0$ is the function for the zero-vector symbol. A
projective symbol such as $[0:1]$ is distinct from that symbol.

For $(u,v)\in C^\perp\times C^\perp$, define $w_i(u,v)=0$
if $(u_i,v_i)=(0,0)$ and $w_i(u,v)=[-v_i:u_i]$ otherwise.
For $p=P_C/R$ we have
\begin{equation}\label{eq:char}
                   p=\sum_{u,v\in C^\perp}F_{w(u,v)} .
\end{equation}
Indeed for a nontrivial additive character $\chi$ of $\F_q$,
$\sum_{u\in C^\perp}\chi(u\cdot X)$ is the density of the uniform
law on $C$ relative to the uniform ambient word. For $X\in C$
every term is one. Otherwise $u\mapsto u\cdot X$ maps $C^\perp$
onto the field with equal fibre sizes, so the sum vanishes
even when $\chi$ has a nontrivial kernel. Multiply the
expressions for $X,Y$ and condition on the symbols of the ambient
pair. At a nonzero symbol we average over its $q-1$ nonzero
representatives. The character average is one for an orthogonal
pair and $-1/(q-1)$ otherwise. At a zero symbol it is always one.
This proves the product-partition identity~\eqref{eq:char}
directly, in the setting of~\cite{GL,Yang}.

Writing a pair of dual words as a $2\times2$ message matrix
times a dual generator, group the sum by matrix rank. Rank
zero gives one. For rank one, the zero positions are the class
of the kernel line, possibly empty, and the remaining symbols
all equal the perpendicular of the image line. Each kernel and
image choice occurs $q-1$ times. For an empty kernel class there are equally many choices of
an unused direction in both lists. Thus the terms of ranks zero
and one cancel in $p-p'$, where $p'=P_{C'}/R$.

Rank two gives the projective orbit $\mathcal B$ of the dual
column directions, with multiplicity $q-1$ per word. The fixed
perpendicular map is itself projective. Each orbit has size
$g=q(q^2-1)$ because three distinct directions fix the action.
The orbits $\mathcal B,\mathcal B'$ are disjoint by inequivalence.
Consequently
\begin{equation}\label{eq:delta}
  \Delta=p-p'=(q-1)\left(\sum_{w\in\mathcal B} F_w
                       -\sum_{w\in\mathcal B'} F_w\right).
\end{equation}

\subsection{Separating the two orbits}

For projective $a,b$, summing over $R_1$ gives
\[
 \E f_a=0,\qquad \E(f_af_b)=\frac{\mathbf1\{a=b\}}{q-1},
                   \qquad \E|f_a|=2/q .
\]
Since every rank-two symbol is projective, orthogonality and
the triangle inequality respectively give
\begin{equation}\label{eq:l2}
 \E_R\Delta^2=2g(q-1)^{2-h},\qquad
 \TV(P_C,P_{C'})\le g(q-1)(2/q)^h .
\end{equation}
Each density is bounded by $q^4$, the number of summands
in~\eqref{eq:char}. Factoring the difference of squares yields
\[
 H^2(P_C,P_{C'})\ge \frac{\E_R\Delta^2}{4q^4}.
\]

For a lower bound in total variation we isolate a single term
without paying an exponential penalty for the other terms.
Fix $w\in\mathcal B$ and four positions exhibiting the
cross-ratio discrepancy. On those positions use
$u_a(z)=-\mathbf1\{z\ne0,\ z\ne a\}$ with $a=w_i$.
Then $\E(u_a f_b)=\mathbf1\{a=b\}/q$. On all other positions
use the sign of $f_{w_i}$. Let $U$ be the product of these
functions. Only $w$ survives in $\E_R(U\Delta)$. Three matches
fix its projectivity and the fourth excludes the other orbit.
As $|U|\le1$,
\begin{equation}\label{eq:tvlower}
 2\TV(P_C,P_{C'})\ge |\E_R(U\Delta)|
                =(q-1)q^{-4}(2/q)^{h-4}.
\end{equation}
Together with $h\le r+2$, these estimates prove both lower
bounds in Theorem~\ref{thm:dist}.

\Needspace{10\baselineskip}
\section{A matching example and sample bounds}\label{sec:sampling}

\subsection{Four balanced classes}

Return to the two inequivalent dual configurations on four
directions in Section~\ref{sec:recover}. Choose the sizes of
their four classes to differ by at most one. We have $h=r+2$
and the upper bound for total variation follows
from~\eqref{eq:l2}. For Hellinger distance, small values of the
densities prevent a direct division by their square roots.
We instead use the pointwise bound
\begin{equation}\label{eq:mixed}
  d=(\sqrt p-\sqrt{p'})^2\ \le\ \Delta^2+|1-p|\,|\Delta|.
\end{equation}
Indeed $pd\le\Delta^2$ and $d\le|\Delta|$, so split
$d=pd+(1-p)d$.

In bounding the expectation of the second term, expand
\eqref{eq:char} and~\eqref{eq:delta} and use the triangle
inequality. There are only $O_q(1)$ terms. Each is a product
moment $\E_R|F_w F_v|$, with $w$ a rank-two word from either
orbit and $v$ coming from a matrix of positive rank for $C^\perp$.
For $a$ projective the local factors are
\[
 \E|f_a f_b|=
 \begin{cases}
 1/(q-1) & b=a,\\
 4/q^2   & b\ne0,\ b\ne a,\\
 2/q     & b=0.
 \end{cases}
\]
Relative to the first factor, put
$A_0=2(q-1)/q$ for a zero and $B_0=4(q-1)/q^2$ for a mismatch.
For rank-two $v$ every relative factor is at most one.
For rank-one $v$ there are at most $k=\ceil{h/4}$ zeros.
The remaining symbol is constant, so matches occur in at most
one class of $w$, hence at most $k$ times. Since $A_0>1>B_0$,
\[
        \E_R|F_w F_v|
      \le (q-1)^{-h} A_0^k B_0^{h-2k}
      =O_q\big((q-1)^{-h}\big).
\]
In fact $A_0B_0^2=32(q-1)^3/q^5\le27/32$ for $q\ge4$,
and $0\le4k-h\le3$. Thus \eqref{eq:mixed} and~\eqref{eq:l2}
give the required Hellinger upper bound. This completes the
proof of Theorem~\ref{thm:dist}.

\Needspace{9\baselineskip}
\subsection{Testing and reconstruction with a known matroid}

Each sample below is one full paired record from fresh independent
words. The following statement concerns statistical information,
with no limit on computation.

\begin{corollary}\label{cor:sample}
Fix $q\ge4$ and $r\ge2$.
\begin{enumerate}
\item Among pairs of inequivalent rank-$r$ codes with the same
labelled matroid, the worst sample size for testing two specified
candidates with both error probabilities at most $1/3$ is
$\Theta_q((q-1)^r)$.
\item Given the labelled matroid and $0<\varepsilon<1$, one can
recover the diagonal class with error at most $\varepsilon$
using
\[
     O_q\left((q-1)^r\log\frac{m+2}{\varepsilon}\right)
\]
samples, where $m$ is given by~\eqref{eq:m} for a chosen basis.
\end{enumerate}
\end{corollary}
\begin{proof}
For two simple hypotheses the affinity $1-H^2/2$ multiplies
over independent samples. The likelihood comparison has sum
of errors equal to the sum of pointwise minima, bounded above by
the affinity. Even if ties count against the true candidate,
the probability of a particular rival scoring at least as high
is at most the affinity, since $P(z)\le\sqrt{P(z)Q(z)}$ wherever
$Q(z)\ge P(z)$. For $N$ records this is at most $\exp(-NH^2/2)$.
Conversely, both errors at most $1/3$ require total variation
at least $1/3$ on the product laws. By Cauchy--Schwarz this
variation is at most the product-law Hellinger distance, which
is at most $\sqrt N$ times the one-record distance. These standard
testing inequalities~\cite{PJL} and Theorem~\ref{thm:dist}
give the first assertion.

For the second, use the at most $m$ coordinate sets in the
reconstruction. Each consists of the $r-2$ contracted columns
and the four columns retained in the quotient. Before contraction
it has rank $r$ and length $r+2$. Its dual has dimension two,
and the known matroid fixes zero columns and the parallel
classes of that dual. There are at most $q+1$ nonzero classes
and at most $(q+1)^{q+1}$ assignments of projective directions
to them. Retain one representative of each possible diagonal
class. Compare their likelihoods on the \emph{unconditioned}
marginal records. Against each incorrect class the probability
of a likelihood at least as high as the true one is bounded
by the product affinity, including ties.

Apply the first bound on affinity with the separation from
Theorem~\ref{thm:dist}. A union bound over the local candidates
and coordinate sets gives the stated sample size. All sets can
use the same records. Once every local class is correct, its
contracted cross-ratio is known and the forest reconstruction
succeeds. For $m=0$ the matroid alone suffices.
\end{proof}

The local comparisons use all observations. Waiting for zero
pairs at $r-2$ specified independent positions, as in the
exact-support argument, would keep only a fraction $q^{-2(r-2)}$
of the records on average.

\subsection{Recovery when only the records are given}

The exact-support argument also reads off the matroid. With
samples, missing a rare pattern could invalidate that step.
We can instead test independence against the possible minimal
dependencies and request only the ranks needed for reconstruction.

\begin{proposition}\label{prop:blind}
For each $q\ge4$ there is an estimator using only $q$ and the
full paired records. For any length-$n$ code of rank $r\ge2$
it recovers the rank and the diagonal class with probability at
least $1-\varepsilon$ whenever $0<\varepsilon<1$ and
\begin{equation}\label{eq:recordcount}
          N\ \ge\ C_q(q-1)^r\log\frac{n+2}{\varepsilon}.
\end{equation}
The rank occurs in the performance guarantee. It need not be
an input to the estimator.
\end{proposition}
\begin{proof}
\emph{A circuit against independent columns.}
On $s$ independent columns the law is the product $R$ of
Section~\ref{sec:distance}. On a circuit of size $s$ the
dual of the restriction is generated by one vector with every
entry nonzero, including for a loop ($s=1$). Hence the circuit
law $Q_s$ is unique up to the unobservable coordinate scalings.
Equation~\eqref{eq:char} now gives
\[
  p_s=\frac{Q_s}{R}=1+(q-1)\sum_{a\in\PP^1(\F_q)}
                       \prod_{i=1}^{s} f_a(z_i).
\]
Indeed the two dual words are multiples of one generator, so
a nonzero pair has the same projective symbol everywhere.
There are $q^2$ summands before grouping, giving $p_s\le q^2$.
By orthogonality,
\begin{equation}\label{eq:circuit}
 H^2(Q_s,R)
 \ \ge\ \frac{\E_R(p_s-1)^2}{(q+1)^2}
 \ =\ \frac{(q-1)^2}{q+1}(q-1)^{-s}.
\end{equation}

\emph{An independence query.}
For a queried set $I$, compare $Q_s$ to the product law on
every nonempty subset of size $s$ in $I$. Declare dependence
if at least one circuit likelihood is at least as large as the
corresponding product likelihood. Use the same $N$ records
throughout. Suppose $|I|\le r+1$ and put
\[
 L=\frac{(q-1)^2}{2(q+1)}\,N(q-1)^{-(r+1)} .
\]
If $I$ is dependent, fix any one circuit it contains. The
probability of missing it is at most $e^{-L}$ by
\eqref{eq:circuit} and the affinity bound. If $I$ is independent,
group possible false positives by $d=r+1-s$. There are at most
$\binom{r+1}{d}\le(r+1)^d$ subsets of this size. Thus for
$(r+1)e^{-L}\le 1/2$ the false-positive probability is at most
\[
   \sum_{d=0}^{r}(r+1)^d\exp\{-L(q-1)^d\}
    \ \le\ \frac{e^{-L}}{1-(r+1)e^{-L}}\ \le\ 2e^{-L},
\]
using $(q-1)^d\ge d+1$.

\emph{Which sets to query.}
Starting with the empty set, scan all labels in a fixed order, keeping a label whenever
adjoining it preserves independence. Use the size of the selected
set as the rank estimate. Test single exchanges to find the bipartite graph.
Choose the $m$ local sets as in Section~\ref{sec:recover}.
Within each such set,
test every subset whose cardinality equals the rank estimate.
When the preceding answers are correct, the estimate is $r$
and the restriction has rank $r$. The independent $r$-subsets
are exactly its bases, which determine its matroid. The local
likelihood comparisons from Corollary~\ref{cor:sample} now
apply. Give an arbitrary answer if the inferred data are
inconsistent.

On the path with correct answers there are at most
\[
                 n+r(n-r)+m\binom{r+2}{2}=O(n^4)
\]
independence queries, all of size at most $r+1$. For the true
code this path is fixed in advance. The first wrong answer,
if any, must occur on it. We can therefore sum the unconditional
error bounds over this fixed path and the local likelihood
comparisons, despite reusing the data. Since $m\le r(n-r)$,
choosing $C_q$ large enough in~\eqref{eq:recordcount} makes
the total at most $\varepsilon$.
\end{proof}

The testing examples force the exponential factor even with the
matroid supplied. We do not claim that either logarithmic factor
in the reconstruction bounds is necessary. A single independence
query on a set $I$ may require exponentially many likelihood
evaluations.

\paragraph{What the observations determine.}
A single-word law determines all visible implications. Paired
laws under the direction criterion determine the feasible
presentation sizes by Corollary~\ref{cor:budgets}. The hard
testing examples concern recovery of the representation.
Two inequivalent representations could still admit the same
proof budgets, so these examples alone give no corresponding
sample lower bound for estimating a minimum proof cost.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}